\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{18354B}
\definecolor{teal}{HTML}{126961}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,pdftitle={The sharp Sidon proportion in Erdos problem 757},pdfauthor={Xiru An}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\secx}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\src}[3]{\href{https://github.com/dawncx0825/JSP-000621-Lean/blob/055473060a851ca4e2678ac83b52ac126492bbfb/JSP621/#1.lean\#L#2}{#3}}
\newcommand{\pr}[1]{\href{https://github.com/TheJustinSunPrize/awards/pull/#1}{\##1}}
\newcommand{\one}{\href{https://github.com/peilinliu66-dev/number-theory-notes/blob/db012ce289bc6803402d1827601ba7cb976285fb/JSP-000621.tex}{Liu v1}}
\newcommand{\three}{\href{https://github.com/peilinliu66-dev/number-theory-notes/blob/408ba48498f5bb07c29dd7352c6378887fac37f5/JSP-000621.tex}{Liu v3}}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\seg}[1]{\par\medskip\noindent{\bfseries\color{teal}#1}\quad}

\newcommand{\repo}{\href{https://github.com/dawncx0825/JSP-000621-Lean/tree/055473060a851ca4e2678ac83b52ac126492bbfb}{\code{05547306}}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink}The sharp Sidon proportion in Erd\H{o}s problem 757\par}
\vspace{6pt}
{\large The centre of a five-edge obstruction and a proof in Lean\par}
\vspace{11pt}
{\large Xiru An}\quad\href{https://github.com/dawncx0825}{\code{@dawncx0825}}
\end{center}
\begin{abstract}
Let $A$ be a finite set of real numbers in which any four points determine
at least five distances. We prove that $A$ contains a Sidon subset of
size at least $5|A|/9$ and that the constant is sharp.
We present a proof with a Lean certificate, building on Peilin Liu's first
manuscript. Our contribution is a repair of the lower-bound argument.
Deleting the centre of a five-edge obstruction separates its two rows.
This gives a counterexample to the marked-edge test in Lemma~10 of
that manuscript. We separate the two-component case, prove a
terminal expansion lemma and replace the contested step in the column
argument by a degree estimate. An intact block would force four degrees
to sum to at most nine, where the construction requires at least twelve.
We identify the precise dependencies of the formal proof and distinguish
our argument from the rank argument in Liu's subsequent revision.
\end{abstract}

\secx{The sharp constant}
Let $A\subset\mathbb R$ be finite. Call it a $(4,5)$-set if every four-element
subset has at least five distinct positive distances. A set is Sidon if its
unordered pair sums, allowing equal summands, are distinct. Write $h(A)$
for the maximum cardinality of a Sidon subset.
\begin{thm}\label{main}
For every $(4,5)$-set $A$, $9h(A)\ge 5|A|$. Moreover
\[
  \inf_{A\ne\varnothing}\frac{h(A)}{|A|}=\frac59,
\]
where the infimum is over finite real $(4,5)$-sets.
\end{thm}
Write $J(A)$ for the family of nonconstant three-term progressions in $A$,
regarded as unordered triples. Write $\tau$ for minimum transversal size.
For $a<b<c<d$, equality of two sums using all four points forces
$a+d=b+c$. Both $b-a=d-c$ and $c-a=d-b$ follow, leaving at most four
distinct distances. With three distinct points a collision is exactly
a progression. Thus $h(A)=|A|-\tau(J(A))$. It suffices to prove
\begin{equation}\label{cover}
                    9\tau(J(A))\le 4|A|.
\end{equation}

\seg{Proof format.} Sections 2--4 prove the local claims behind the
correction. Section 5 assembles the theorem using named, machine-checked
lemmas from \repo. The long induction is supplied as Lean source.
For sharpness we use the upper bound formalized by Open Problems Lab.
Section 6 records versions and attribution.

\newpage
\secx{A counterexample to the marked-edge test}
Use juxtaposition for an unordered edge. A triple system is linear if two
different edges meet in at most one vertex. The class $\cQ$ consists of
linear systems in which every nonempty subfamily $D$ satisfies
$|V(D)|-|D|\ge2$, with neither of the following configurations:
\[
 F=\{h01,h23,h45,024,135\},\qquad Q=\{601,712,623,734,645,750\}.
\]
A marked triple counts for covers but is omitted from the ordinary
system tested for membership in $\cQ$. A piece is connected and critical:
deleting any edge lowers $\tau$. In a system of triples with $b$ marks,
Liu's potential is $P=9\tau-2n-2m-b$, with $n$ vertices and $m$ edges
including the marks. The block score $L$ in Section 3 is zero whenever
there are fewer than six ordinary edges.

\begin{center}
\includegraphics[width=.88\linewidth]{centre.pdf}\\[-2pt]
{\small\itshape Figure 1. Each orange line through $h$ represents one triple.
Deleting $h$ removes all three.}
\end{center}

\begin{prop}\label{counter}
Mark $T=h01$ in $F$. This admissible piece has $P=2$ and $L=0$.
Unmarking $T$ preserves linearity. Its point $h$ is cubic and lies
in an edge whose other two vertices have degree two.
\end{prop}
\begin{proof}
Any two rim vertices miss a spoke. The centre and one rim vertex miss
a row. The set $\{h,0,1\}$ meets every edge, so $\tau=3$.
Omitting $h01$ permits the cover $\{2,5\}$, and omitting $024$ permits
$\{h,1\}$. Permuting the spokes and exchanging rows proves criticality.
The ordinary four edges are linear. Subfamilies with one, two, three
or four edges use at least three, five, six or seven vertices, respectively.
Neither forbidden system fits. Hence $P=27-14-10-1=2$.
All six rim degrees are two, and $d(h)=3$.
\end{proof}

\seg{Where the inference fails.} This is a local counterexample to the
impossibility asserted in \one, Section 8, Lemma 10, in the smaller-piece setting
(order $n+m=12$, so the comparison order must exceed 12).
The preceding \href{https://github.com/peilinliu66-dev/number-theory-notes/blob/db012ce289bc6803402d1827601ba7cb976285fb/JSP-000621.tex\#L1491-L1519}{connectivity assertion} fails already for $F-h$.
In v1 the test is invoked in the accounting and final insertion in
Section 14 (source lines 2484 and 2685). The counterexample invalidates
that inference as stated. It leaves open what additional structure
in those applications can prove. \three\ also gives this witness and
retains a centred copy as an alternative.

\newpage
\secx{Keeping the two rows separate}
Deleting a point removes its incident edges. Components below use only
vertices of surviving edges. The following elementary form of the split
distinguishes connectivity of a copy from connectivity in its host.

\begin{lem}\label{rows}
Suppose a connected triple system $N$ contains $F$ and $d_N(h)=3$.
Then $N-h$ is connected or has exactly two components, one containing
each row. In the second case each deleted spoke has one rim vertex in
each component.
\end{lem}
\begin{proof}
Every component must meet a deleted spoke away from $h$, since otherwise
it was isolated from $h$ in $N$. The three displayed spokes exhaust
the edges on $h$. Each of their six outer points belongs to a surviving
row. Thus each component contains a row. If the two rows are separated,
the displayed incidence pattern gives the crossing assertion.
\end{proof}

For comparison, deleting a rim point of $F$ leaves two spokes joined
by the opposite row. In $Q$, deleting a centre leaves the other star,
and deleting a rim vertex leaves the two stars joined through remaining
rim vertices. Each deletion spans all remaining points.
The formal split is in \src{TerminalEssential}{59-L126}{\code{FHubs.dichotomy}
and \code{TerminalTriple.essential\_cases}}. It explicitly allows a
disconnected remainder. We next give the separate expansion used for
an entire five-edge host.

\seg{Block conventions.} In the following three six-edge systems,
$1,2$ are the ends and the other seven points form the interior.
An extra incidence is a pair $(e,v)$ with $e$ outside the six edges and
$v$ an interior point on $e$. A block with $j$ extra incidences scores
$\max(2-j,0)$. A packing requires disjoint interiors, and $L$ is the
maximum sum of scores. A block of score two is intact.
\begin{center}
\begin{tabular}{cccccccc}
\toprule
Type & \multicolumn{2}{c}{End edges}&\multicolumn{4}{c}{Remaining edges}& Cases\\
\midrule
I   &134&235&367&468&479&589&12\\
II  &134&235&367&468&569&789&12\\
III &183&284&856&879&357&469&6\\
\bottomrule
\end{tabular}
\end{center}
\begin{lem}\label{expand}
Replace any edge $p$ of $F$ by $xA,yB$, where $A,B$ are distinct
two-subsets of $p$ and $x,y$ are fresh. The result is a listed block
with end set $\{x,y\}$.
\end{lem}
\begin{proof}
There are $5\cdot3\cdot2=30$ ordered choices. A row gives type II.
A spoke gives type III if $h\in A\cap B$, and type I otherwise.
For a direct finite check, map $1,2$ to the ends in both orders and
$3,\ldots,9$ to all permutations of the old points, comparing the six
edges as sets. The column at right gives the counts. Explicit relabellings
are certified in \src{TerminalFTable}{85-L91}{\code{FTable.expand}}.
\end{proof}

\newpage
\secx{Expansion in place of the marked-edge test}

\seg{The five-edge host.} Here is the precise application of
Lemma~\ref{expand}. Let $G$ be the old family and $U$ a subset of its
vertices. Assume every old triple meets $U$ at most once. Take
$T\subseteq U$ of size three and suppose $G\cup\{T\}=F$ up to relabelling.
Every point outside $T$ lies on an old edge meeting $T$: for a deleted
row use the spokes, and for a deleted spoke use the other spokes and
rows. Hence $U=T$. If $U$ is the union of the two terminal pairs
$A,B$, the pairs must be distinct. Reinstating $xA,yB$ therefore
produces a block. In the system
\[
                    H=G\cup\{xA,yB,txy\},
\]
where $x,y,t$ are fresh, the only remaining edge is $txy$. It misses
the interior. Thus $H$ cannot have zero score. This proves the
exclusion under the terminal hypotheses, which the marked $F$ in
Proposition~\ref{counter} alone does not supply.
See \src{TerminalFBlock}{79-L152}{\code{Terminal.no\_spoke}}
and \src{CopyCubic}{96-L111}{\code{Label.F\_proper}}.

\seg{The column with a retained arm.} A different argument is needed
when more edges remain. Write $C=G\cup\{T\}$ with $T=zbc$,
$T\notin G$, and let $V$ be the upper row containing $z$, distinct
from $T$. Allow $V$ to be absent from $G$. Use the ordinary potential $P(C)=9\tau(C)-2|V(C)|-2|C|$,
even for the designated arm $T$. We adapt the three-edge replacement
of \one, Lemma 11. The new step is the transfer away from $V$ and
the bound on four degrees. For fresh $t,x,y$, put
\begin{equation}\label{expand2}
                M=G\cup\{txy,xzb,yzc\}.
\end{equation}
Suppose $C$ is a connected critical linear triple system and
$G\in\cQ$. Then $M\in\cQ$: append the two arms and then the leaf
edge, each with a fresh vertex. Linearity is preserved, sparsity follows
by removing the last appended edge, and a forbidden copy cannot use a
fresh vertex of degree one. Connectivity follows by replacing $T$ with
the connected three-edge family on its old and new vertices.

Criticality gives $\tau(G)=\tau(C)-1$. Every minimum cover of $G$
misses $T$. A cover of $M$ requires at least one fresh vertex, and if
it uses only one, its old part must meet $T$ to hit both arms.
Conversely a minimum cover of $G$ together with $x,y$ suffices. Therefore
\[
 \tau(M)=\tau(C)+1,\quad |V(M)|+|M|=|V(C)|+|C|+5,\quad P(M)=P(C)-1.
\]
The expansion is critical. Omitting $txy$ allows $z$ with a minimum
cover of $G$. Omitting one arm allows the fresh endpoint of the other.
For an old edge, a saving cover of $C$ after its deletion meets $T$,
so one fresh endpoint suffices. Finally $t,x$ cannot occur together
in a minimum cover, since $t$ would be redundant.
See \src{CrownLift}{82-L112}{\code{CrownLift}} and
\src{CrownClass}{11-L42}{\code{Crown.closed}}.

\newpage
\subsection*{The four-vertex estimate}
Write $d_C(u)$ for the number of edges of $C$ through $u$. Assume $d_G(u)\le2$ for $u\in V\setminus\{z\}$ and
$d_C(z)\ge2$. Use the induction conclusion for the smaller expansion
$M$: a maximum packing of positive blocks has score $L$ with
$2P(M)-L\le2$, and equality requires all its blocks to be intact.
These are precisely the numerical clauses of
\src{WeakScore}{17-L22}{\code{Core}} after excluding the pair-compatible
alternative by the leaf. The strict size comparison for this use of
induction appears in \src{ColumnPivot}{135-L148}{\code{FirstQ.pivot}}.

\begin{prop}\label{pivot}
Either there is a packing of blocks based in $G\setminus\{V\}$,
scored in $C$, of total score $s$ with $2P(C)-s\le4$, or for every
four-element set $Y\subseteq V(C)\setminus\{z\}$,
\[
                          \sum_{u\in Y}d_C(u)\le9.
\]
\end{prop}
\begin{proof}
A block cannot use $txy$. In the table any edge with all three block
degrees at most two has all three equal to two, whereas $d_M(t)=1$.
Consequently $x,y$ cannot be interior points, since each is now on at
most one base edge. Any block using an arm contains $z$ in its interior:
each base edge has at most one end. A positive block based wholly in
$G$ cannot use $V$. Indeed, if $z$ were an end on $V$, its block
degree would be one and the other two degrees at most two, violating
the same test. If $z$ were interior, the two fresh arms would give
two extra incidences, reducing the score to zero.

Thus at most one selected block fails to transfer, since all such
blocks contain $z$ internally. Scores of the others can only increase
on passing to $C$, by the vertex degrees in \eqref{expand2}.
If the lost block is defective, the induction inequality is strict,
so $2P(C)-s\le1+2+1=4$. With no loss the bound is immediate.

If an intact block is lost, it contains both arms since $z$ is internal.
Its ends are $x,y$ and its interior contains $z,b,c$. Every old edge
lies in this block: an omitted old edge cannot touch its interior by
intactness or its fresh ends by construction. All omitted old edges
together would then be separated from the block and $txy$, contrary
to connectivity. Thus all old vertices are interior. Their seven
interior places have total block degree $18-2=16$. The centre uses
$d_C(z)+1\ge3$, and the two places outside $Y\cup\{z\}$ use at least
two each. The remaining sum is at most $16-3-4=9$, as certified in
\src{ColumnCrown}{106-L142}{\code{Crown.column\_full}}.
\end{proof}

\seg{Why this suffices.} In the final insertion, both arms survive.
Their disjoint outer pairs give four points of degree at least three
when no old incidence is lost (\src{ColumnForm}{40-L81}{\code{saving}}).
Hence $12>9$ forces the packing alternative. Here $P(C)\ge3$,
so $s\ge2$. Removing blocks using the added triple $X$ leaves score
zero by \src{ColumnPay}{60-L112}{\code{paid}} with zero charges.
At most one block used $X$, so it was intact. This is exactly the
case ruled out by \src{ColumnFull}{60-L88}{\code{no\_intact}} in the
column geometry. The argument does not require $C-z$ to be connected.

\newpage
\secx{Proof of Theorem~\ref{main} with the Lean certificate}
All declarations in this section refer to the fixed tree \repo.
We state explicitly which larger formal results we use.

\seg{Lower bound.} Suppose \eqref{cover} fails. By
\src{Main}{50-L56}{\code{target\_iff}} the supremum cannot then be $5/9$.
The progression systems are in $\cQ$. In particular, distinct edges have
different midpoints, and neither extreme point of a subfamily is a midpoint,
giving the gap of two. For the full reduction, including exclusion of
$F,Q$, see \src{Insertion}{13-L34}{\code{leastQ\_of\_failure}}.
Minimization uses the order $|V(H)|+|H|$ over all systems in $\cQ$. \src{FirstQ}{27-L58}{\code{firstQ\_of\_failure}} selects
a connected critical system $H\in\cQ$ at which the numerical assertion
\code{Core} first fails. All smaller systems in the class supply the
induction hypothesis, including those built by replacement.

The reduction \src{SharedOnly}{12-L46}{\code{FirstQ.shared\_only}}
gives a terminal set of at least three points. For a chosen terminal
triple $T$, the inserted system $N=G\cup\{T\}$ contains an $F$ with
a second obstruction sharing precisely the edge $T$ and no other
vertices outside that edge. In the formal reduction, the alternative
where all vertices of the copy are essential first uses
\src{FiveFrame}{52-L70}{\code{Label.frame}}. This calls the five-edge
exclusion of Section 4 and obtains connected deletions on the rim.
\src{ColumnFinish}{147-L154}{\code{ColumnEdit.impossible}} excludes
the resulting column by successive edits. The final edit uses
Proposition~\ref{pivot} through \src{ColumnTie}{24-L59}{\code{raised}
and \code{tie}}. These are applications within a longer induction.
The formal arguments for the intervening reductions are part of the certificate.

Let $w$ be the centre of the remaining $F$. The common row has
degree three at each point. If $d_N(w)=3$, the shared-row induction
transfers degree three to the opposite row, contradicting the exclusion
of an entirely cubic copy. Together with the upper bound of four this is
\src{LastHub}{13-L36}{\code{four\_hub\_of\_failure}}, which supplies
a shared-row witness, its induction data and $d_N(w)=4$.
For that very witness, \src{HubCubic}{12-L31}{\code{SharedRow.hub\_cubic}}
takes $d_N(w)\le4$ and proves $d_N(w)=3$ by deletion at $w$.
This contradiction proves \eqref{cover}. See the assembled proof in
\src{Solution}{13-L30}{\code{JSP621.Solution}}.

\seg{Sharpness.} The
\href{https://github.com/dawncx0825/JSP-000621-Lean/blob/055473060a851ca4e2678ac83b52ac126492bbfb/OPL/Erdos757/FiveNinths.lean}{Open Problems Lab certificate}
uses the following rational sets,
\[
 S_0=\{0,49,75,83,98,101,117,119,121,159,269\},\qquad
 S_{k+1}=S_0\cup(101+\tfrac{18}{269}S_k).
\]
It proves that these sets
are $(4,5)$-sets and that $|S_k|=11+9k$ and $h(S_k)\le7+5k$.
Embedding the rational sets in $\mathbb R$ preserves all relations.
Since $(7+5k)/(11+9k)\to5/9$, no larger constant works. This proves
Theorem~\ref{main}.\hfill$\square$

\seg{Scope.} We prove the real-set statement, including the empty set
in the lower bound. We do not claim Liu's stronger abstract inequality
$9\tau\le4n-2$ for the entire class as a separate result here.

\newpage
\secx{Evidence and attribution}

\seg{Contribution.} Peilin Liu proposed the sharp lower bound and supplied
the critical-system strategy in \one\ (mathematical submission \pr{5819}).
Xiru An directed the Lean proof and contributed the treatment of the
disconnected centre, the terminal expansion and the column argument
above. OpenAI Codex assisted extensively with mathematical reasoning,
formalization, checks and writing. The upper bound is due to an
\href{https://erdosproblemaday.com/submission/7bkzb8}{anonymous contributor},
formalized by Christopher Gilson / Open Problems Lab. The project builds
on prior work by Ma and Tang, Amin Ouahchi, Pan Arabica Systems and
others identified in the
\href{https://github.com/dawncx0825/JSP-000621-Lean/blob/535930fa5d701ba79f5bb9fddbf5c217db1ea81f/ATTRIBUTION.md}{source and licence record}.

\seg{Chronology.} Times are GitHub repository activities or PR openings
in December 2026 (UTC). Links point to the cited versions.
A push dates a repository event. It does not by itself date first public
visibility or private discovery.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Day and time & Record & Content\\
\midrule
14 15:48:08 & \one & Five ninths for Sidon subsets of $(4,5)$-sets\\
14 18:51:05 & \href{https://github.com/dawncx0825/JSP-000621-Lean/blob/fc02779b9368caff8ada6f52dfbed6df35cc6b5e/JSP621/TerminalEssential.lean}{\code{fc02779b}} & Explicit two-component alternative\\
14 18:58:04 & \href{https://github.com/dawncx0825/JSP-000621-Lean/blob/de83df05b530881e7042aedcaf1c2e67eccc4046/ATTRIBUTION.md}{\code{de83df05}} & Disconnected centre noted in writing\\
14 20:21:32 & \href{https://github.com/dawncx0825/JSP-000621-Lean/blob/2f4dc2dcfe1a9902e9ea164a074dfdecfa09b74d/JSP621/ColumnPivot.lean}{\code{2f4dc2dc}} & Column argument including the degree estimate\\
14 20:33:02 & \repo & Complete real-set proof in Lean\\
14 21:17:03 & \pr{5822} & An submits the complete proof for Lean review\\
14 23:40:40 & \href{https://github.com/peilinliu66-dev/number-theory-notes/blob/13a5f699f19ba3d0d8a31c215eca3cff9426f656/Erdos757/OPL/Liu757/Sources.lean\#L78-L96}{\code{13a5f699}} & Liu's Lean branch records the corrected test\\
15 03:01:29 & \pr{5830} & Liu cites \pr{5822} and reports a separate proof\\
15 03:09:56 & \three & Revised Lemma 10 and Section 14 argument\\
\bottomrule
\end{tabular}
\end{center}
Liu's \href{https://github.com/peilinliu66-dev/number-theory-notes/compare/db012ce289bc6803402d1827601ba7cb976285fb...408ba48498f5bb07c29dd7352c6378887fac37f5}{revision}
retains a centred $F$ and excludes it in Section 14 by comparing ranks
of exterior pairs. It cites his \href{https://github.com/peilinliu66-dev/number-theory-notes/blob/408ba48498f5bb07c29dd7352c6378887fac37f5/JSP-000621.tex\#L3193-L3196}{own Lean development}. The reference to
\pr{5822} establishes awareness in the text of \pr{5830}. We have
no evidence establishing how Liu first found the exception. The
contribution asserted here rests on the earlier proof and its content.

\seg{Proof audit.} Start with \code{JSP621.erdos\_757} in \repo,
using Lean 4.37.0-rc2. The axiom report contains only \code{propext},
\code{Classical.choice} and \code{Quot.sound}. Traversing the Lean
declaration bodies and separately tracing the
\href{https://github.com/dawncx0825/JSP-000621-Lean/blob/535930fa5d701ba79f5bb9fddbf5c217db1ea81f/verification/VERIFIED.md}{recorded solution export}
both reach \code{Terminal.no\_spoke}, \code{FTable.expand},
\code{ColumnBill.tie} and \code{Crown.column\_full}.
Within the project, neither traversal reaches \code{TerminalTriple.essential\_cases}
or \code{Terminal.no\_low\_pair}. These document the diagnosis.
The proof uses the separate arguments of Section 4. Reproduction
scripts and the exact paths accompany this paper.
\end{document}